\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Statistical and Perfect Privacy in Two-Party Sampling},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\eps}{\varepsilon}

\title{\bfseries\fontsize{17}{20}\selectfont Statistical and Perfect Privacy\\[2pt] in Two-Party Sampling}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Can two parties privately sample a common output with arbitrarily
small statistical error when perfect privacy is impossible?
We give a strictly positive rational table with three inputs per
party and nine outputs that answers this question affirmatively.
The parties can sample the prescribed law exactly with simulation
error at most $\varepsilon$ using $O(\log(1/\varepsilon))$ bits in
the worst case. Every protocol with this error requires
$\Omega(\log(1/\varepsilon))$ expected messages even under uniform
inputs. No perfectly private protocol exists, even allowing
almost-sure termination with infinite expected communication.

The construction uses a sequence of alternating splits of the
two posterior distributions. A rare branch repairs the output law
exactly. A separately convex function bounds how quickly a protocol
can reach the prescribed terminal distributions. We assume independent
private coins, no setup and security against either passive corruption.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed an investigation of open problems in secure
computation with OpenAI's Codex. He asked for a review of results
omitted from the earlier papers, with particular attention to
questions posed in the literature. He selected the separation
between statistical and perfect privacy for a separate treatment
with a communication bound.

OpenAI's GPT-6.3 Astra developed the nine-output construction and
the quantitative obstruction. Separate model runs reconstructed
the posterior argument and gave a version with a fixed input prior.
Codex wrote the manuscript, checked the probabilities by exact
arithmetic and formalized the separation and both communication
bounds in Lean. The formalization led to a shorter repair step.

\clearpage
\pagenumbering{arabic}
\section{Introduction}
Alice and Bob receive private inputs. They want to draw the same
random answer from a prescribed distribution depending on both
inputs. Each party should learn only what its own input and the
answer reveal. If the extra information can be made arbitrarily
small, can it be eliminated altogether?

Basu, Khorasgani, Maji and Nguyen~\cite[Section~2]{BKMN25}
asked this question for randomized functionalities. We give a
finite example for which the output distribution can be made
exact at every accuracy, yet the limiting privacy guarantee
cannot be attained by any terminating protocol.

\begin{theorem}\label{thm:main}
There is a rational table $G$ with three inputs on each side
and nine possible common outputs, with every entry at least
$1/160$, having the following properties in the model of
Section~\ref{sec:model}.
\begin{enumerate}
\item For $0<\eps<1/2$ there is a protocol with exact agreement,
the exact prescribed law and worst-input simulation error at
most $\eps$, using at most $2\ceil{\log_2(9/\eps)}+9$ bits.
\item Every protocol of error at most $\eps$ uses
$\Omega(\log(1/\eps))$ expected messages under independent uniform
inputs as $\eps\downarrow0$. This holds even if agreement and the
output law are required only through the simulation guarantee.
\item There is no perfectly private implementation with almost-sure
termination on every input.
\end{enumerate}
\end{theorem}

\pa{Idea}
A public transcript determines a pair of posterior input
distributions. A message changes one posterior and preserves its
conditional mean. At a perfectly private terminal transcript the
pair is prescribed by the answer. We choose nine terminal pairs
and a sequence of intermediate pairs converging to the uniform
prior. Starting at the $N$th intermediate pair, one can reach the
terminals in $O(N)$ messages. From the prior the parties can reach
that starting pair with probability $1-O(2^{-N})$. On the remaining
branch Alice discloses her input so that Bob can repair the law.

Why can no protocol remove that rare branch? In coordinates centered
at the prior, exact privacy would force the two posteriors to stay
on the union of the coordinate axes. Half the prescribed mass is
off the axes. For approximate privacy a potential measures how
far a transcript can move away from the axes in one step. Its
growth bound yields the expected communication lower bound.

\pa{Related work}
Aumann and Hart~\cite[Example~5.5 and Proposition~5.6]{AH}
give a nonclosed attainability example for alternating martingales
with a continuum of terminal points. We use a finite set, fixed
rational masses and a prescribed conditional law. The geometric
description of secure computation and decision procedures for
specified communication budgets are due to Basu et al.~\cite{BKMN22}.
Our argument uses only the elementary splitting rule. It does not
require a decision procedure for existence at some finite depth.
The undecidability result in \cite{PS} distinguishes instances
having exact protocols from instances with strictly positive infimum
of simulation error. Here that infimum is zero and is unattained.
Even expected communication has to diverge, whereas the positive
instances of that reduction have bounded expected cost at zero error.

\section{The model and the posterior estimate}\label{sec:model}
The inputs are $a,b\in\{0,1,2\}$. The target probability of label
$z$ is $G_z(a,b)$. The parties use independent private random tapes,
independent also of the inputs, without setup. At each node of the
public transcript tree the next sender is specified. Messages have
finite or countable alphabets. Termination is recognized by both
parties and occurs almost surely on every input. At termination
they compute local outputs $Z_A,Z_B$. The view $V_P$ contains the
local input, private tape, transcript and output of party $P$.

For each party there must be a simulator $S_P$ such that for every
input pair, with $i_A=a,i_B=b$ and $Z\sim G(a,b)$,
\[
 \TV\big(\mathcal L(V_P,Z_A,Z_B\mid a,b),
         \mathcal L(S_P(i_P,Z),Z,Z\mid a,b)\big)\le\eps.
\]
Total variation is the supremum of absolute event differences.
When counting bits use prefix codes known at each node. The
protocols we construct use finite rational choices, realizable by
independent fair bits with almost-sure local termination. The
lower bound allows arbitrary measurable private computations.

Give the inputs independent uniform laws for analysis. Conditioning
on a positive-probability prefix imposes one consistency event
on each local record, so the records remain independent.
In particular the input posterior is $p\otimes q$. Alice's message
can only change $p$, to a random $p_j$ with mean $p$. Conversely
any split $p=\sum_j\theta_jp_j$ is implemented on local input $a$
by sending $j$ with probability $\theta_jp_j(a)/p(a)$.
Null conditioning events can be filled arbitrarily. Bob acts
symmetrically.

For each label put $\lambda_z=\sum_{a,b}G_z(a,b)/9$ and let
$R_z(a,b)=G_z(a,b)/(9\lambda_z)$. Append Alice's output to the
transcript as one message for analysis. Write $t$ for the augmented
transcript, $\sigma_t$ for its mass, $z(t)$ for its label, $\mu$
for the law of that label, and $p_t,q_t$ for its posteriors.

\begin{lemma}[Posterior estimate, cf.~\cite{PS}]\label{lem:posterior}
If $\gamma=\min_{a,b,z}G_z(a,b)>0$, then
\[
 \|\mu-\lambda\|_1+
   \sum_t\sigma_t\|p_t\otimes q_t-R_{z(t)}\|_1
       \le 6(1+2/\gamma)\eps .
\]
\end{lemma}
\begin{proof}
Denote the original transcript by $u$. For each fixed input pair,
project both simulation comparisons to $(u,Z_A)$. Its real law
is within $\eps$ of each of $G_z(a,b)U_{az}(u)$ and
$G_z(a,b)W_{bz}(u)$, where $U,W$ are simulator transcript laws.
Restricting their difference to the label $z$ gives
$\TV(U_{az},W_{bz})\le 2\eps/G_z(a,b)$. Fix $b_0$ and use
$W_{b_0z}$ for every $U_{az}$. Under the prior the joint law of
$(a,b,t)$ is therefore within $\delta=2(1+2/\gamma)\eps$ in
$\ell^1$ of $\lambda_z R_z(a,b)W_{b_0z}(u)$.
Projection bounds the label discrepancy by $\delta$. It also
bounds the cost of replacing $\lambda_z W_{b_0z}(u)$ in this
expression by $\sigma_t$ by $\delta$. The resulting joint
discrepancy is the second term in the display and is at most
$2\delta$.
\end{proof}

\section{A rational table}
Write $e_0,e_1$ for the two coordinate vectors in the plane.
Indices are taken modulo two. Use the affine coordinates
\[
 L(x)=(4+x_0,4+x_1,4-x_0-x_1)/12,\qquad
 w_i=e_{i+1}-2e_i.
\]
The prior is $(L(0),L(0))$. Define nine labels by plane pairs
$z=(x_z,y_z)$ and masses as follows.
\[
\begin{array}{c|c|rr}
 z &(x_z,y_z)&60\lambda_z\ (i=0)&60\lambda_z\ (i=1)\\ \hline
 A_i^0&(w_i,0)&12&8\\
 A_i^1&(w_i,e_{i+1})&4&1\\
 B_i^0&(0,w_i)&4&6\\
 B_i^1&(e_i,w_i)&8&2\\
 U&(e_0,e_0)&15&\text{--}
\end{array}
\]
There is a single label $U$. Set
\begin{equation}\label{eq:table}
 G_z(a,b)=9\lambda_z L(x_z)_a L(y_z)_b .
\end{equation}
All coordinates used are positive after applying $L$. Direct
substitution gives $\sum_z\lambda_z x_z=\sum_z\lambda_z y_z=0$
and $\sum_z\lambda_z x_z y_z^\top=0$. Thus the mixture of product
posteriors is the uniform product, proving normalization. The
minimum entry is $1/160$. In particular the posterior in
Lemma~\ref{lem:posterior} has target
$R_z=L(x_z)\otimes L(y_z)$. The labels with both vectors nonzero
have mass $(4+8+1+2+15)/60=1/2$.

\section{Exact sampling with small leakage}
Use $t_n=(2^{n+1}-1)^{-1}$ and fix $N\ge1$. We describe the
splits in plane coordinates. Starting at zero, Alice and then
Bob split their coordinates between $t_N e_{N\bmod 2}$ and
$-e_{N\bmod 2}$, with probabilities $1/(1+t_N)$ and
$t_N/(1+t_N)$. Stop this procedure on the first negative branch
and call it a failure. The prior failure probability is
\[
  1-(1-2^{-N-1})^2<2^{-N}.
\]
After two successes, process $n=N-1,\ldots,0$ in decreasing order.
At stage $n$ put $i=n\bmod 2$. Both coordinates start at
$t_{n+1}e_{i+1}$. First Alice, then Bob if Alice continued, split
according to
\begin{equation}\label{eq:split}
 t_{n+1}e_{i+1}
      =t_{n+1}w_i+(1-t_{n+1})t_ne_i .
\end{equation}
On Alice's exit at $w_i$, split Bob's coordinate between $0$
and $e_{i+1}$ to obtain $A_i^0$ or $A_i^1$. On Bob's exit at
$w_i$, split Alice's coordinate between $0$ and $e_i$ to
obtain $B_i^0$ or $B_i^1$. Both final splits have the unique
probabilities preserving the mean. Two continuations reach
$(t_ne_i,t_ne_i)$. At the end $t_0=1$, giving $U$.

\begin{lemma}
At depth parameter $N$ the successful mass of each label is at
most $\lambda_z$, and its posterior is exactly $R_z$.
\end{lemma}
\begin{proof}
For $q=2^{-n-2}$, the unconditional probability of reaching stage
$n$ is $(1-q)^2$. This holds initially and the two continuations
multiply it by $(1-t_{n+1})^2=((1-2q)/(1-q))^2$.
Since $t_{n+1}=q/(1-q)$ and $t_n=2q/(1-2q)$, the four exit
masses in table order are
\[
  q(1-2q),\quad q^2,\quad q(1-4q),\quad 2q^2 .
\]
The final mass of $U$ is $1/4$. The sums of $q$ over the even
and odd nonnegative indices are $1/3,1/6$, respectively. For
$q^2$ the sums are $1/15,1/60$. Substitution gives exactly the
nine stated masses in the infinite series. Each finite truncation
keeps a subset of the nonnegative terms. The posteriors follow
from the final splits.
\end{proof}

Write $G^{\rm good}$ for the conditional output subprobabilities
of these successful leaves. Bayes' rule and \eqref{eq:table} give
$G^{\rm good}_z(a,b)\le G_z(a,b)$ entrywise. On failure Alice
sends her input to Bob. He now knows both inputs, so he can sample
from the corresponding row of $G-G^{\rm good}$ normalized by its
sum. He announces the label and both parties output it. A zero
row cannot fail on those inputs. This procedure gives the exact law on every input.

Given an ideal label $z$, the simulator selects each successful
transcript $t$ of that label with probability $\sigma_t/\lambda_z$.
On the remaining probability it uses any view with the given
local input and output. On the matched part, the ideal joint mass
of transcript and label at $a,b$ equals
$9\sigma_t L(x_z)_a L(y_z)_b$, exactly the real mass. Given the
transcript and local input the local tape law is independent of the
other input by the consistency events of Section~\ref{sec:model}.
The simulator samples this conditional law. Thus the entire
comparison loses at most the failure probability for that input
pair, which is at most nine times the prior failure probability.

The two initial choices and each ordinary split are binary.
There are at most two choices per stage and one final resolving
bit. On a successful path each party sends at most $N+2$ bits.
On failure Alice uses two further bits to send her input and Bob
uses four to announce one of nine labels. Including the initial
choices, Alice then sends at most three bits and Bob at most five.
Thus $2N+3$ bits for the tree and six for repair give the uniform
bound $2N+9$. Taking $N=\ceil{\log_2(9/\eps)}$ proves
the upper bound.

\section{Why expected communication must diverge}
For any protocol use the augmented transcript of
Section~\ref{sec:model}, with stopping time $T$ in messages.
Freeze both posteriors after termination. Write $x,y$ for the
plane coordinates at any time, so $L(x),L(y)$ are the posteriors.
These coordinates range over a fixed compact triangle. Define
\[
 V(x,y)=\|x\|_1\|y\|_1,\qquad a_+=\max(a,0).
\]
We need a function which charges deviations from the terminal
geometry even when the process has not yet stopped. Use
\[
\begin{array}{ll}
 \ell_{i,+}(y)=y_i+5y_{i+1}, &\ell_{i,-}(y)=y_{i+1},\\
 k_{i,+}(x)=x_{i-1}+5x_i, &k_{i,-}(x)=x_i .
\end{array}
\]
For $\sigma\in\{+1,-1\}$ use the corresponding sign as subscript.
Put
\[
 F(x,y)=\sum_{i,\sigma}
 \left((\sigma x_i)_+(\|y\|_1-\ell_{i,\sigma}(y))_+
       +(\sigma y_i)_+(\|x\|_1-k_{i,\sigma}(x))_+\right).
\]
This function is nonnegative and convex in either argument with
the other fixed. It vanishes at every mark. Indeed the axis cases
are immediate. At $(w_i,e_{i+1})$ the two active $\ell$ forms
both give one, and $k_{i+1,+}(w_i)=3$. At $(e_i,w_i)$
the active $k$ forms give one and $\ell_{i,+}(w_i)=3$.
At $U$ the two relevant forms are at least one.

\begin{lemma}\label{lem:growth}
For the potentials at message time $t$,
$\E F_t\le\E F_T$ and
$\E V_{t+1}\le5\E V_t+\E F_{t+1}$.
\end{lemma}
\begin{proof}
Separate convexity and conditional Jensen give a submartingale
for $F$. It is bounded and the process terminates almost surely,
so bounded convergence gives the first assertion. For a split
changing $y$ to $y'$ use
\[
 (\sigma x_i)_+\|y'\|_1\le
 (\sigma x_i)_+\ell_{i,\sigma}(y')
 +(\sigma x_i)_+(\|y'\|_1-\ell_{i,\sigma}(y'))_+ .
\]
Take conditional expectations. The linear form averages to its
value at $y$, at most $5\|y\|_1$. Summing over both signs and
indices gives the result since $\sum_{i,\sigma}(\sigma x_i)_+
=\|x\|_1$. For an Alice split use $k$ instead. The inequality
also holds on frozen paths.
\end{proof}

Both potentials are Lipschitz on the compact posterior domain.
Projecting the product discrepancy to either marginal contracts
the $\ell^1$ distance. The inverse of $L$ there is affine.
Lemma~\ref{lem:posterior} therefore gives
\[
 \E F_T=O(\eps),\qquad
 \E|V_T-V(x_{z(T)},y_{z(T)})|=O(\eps).
\]
We start at $V_0=0$. Iteration of Lemma~\ref{lem:growth} yields
$\E V_t=O(5^t\eps)$. Marks off the axes have $V\ge1$, and
their observed mass is at least $1/2-O(\eps)$. On $T\le t$
we have $V_t=V_T$. Consequently
\[
 \Pr[T>t]\ge 1/2-O(5^t\eps).
\]
At zero error this contradicts almost-sure termination. At positive
error choose $t=\floor{\tfrac12\log_5(1/\eps)}$. The expected
message count is at least $t\Pr[T>t]-1$ before appending Alice's
label. This proves Theorem~\ref{thm:main}.

\appendix
\section{Formal verification}
\small
The file \texttt{SamplingGap.lean} imports \texttt{PrivateSampling}
from the companion paper~\cite{PS}. We use its finite transcript
cuts, \texttt{Protocol.cut\_error} for the posterior estimate,
and \texttt{tape\_perfect\_iff} for measurable private tapes.
The following names are in \texttt{SamplingGap.Nine}.

\pa{The obstruction}
\texttt{model}, \texttt{floor} and \texttt{marks} check the nine labels,
the bound $1/160$ and the two potentials at every mark.
The proof uses unnormalized marginals. \texttt{next\_step} and
\texttt{report\_step} handle a message and the final output.
\texttt{keep} and \texttt{growth} compare two finite cuts. They charge
omitted probability mass at the deeper cut and allow countable
message alphabets. \texttt{terminal} controls both potentials by
posterior error and \texttt{axis} bounds the mass on the axes using
simulation. For any terminating protocol with simulation error
$\eps$, \texttt{tail} proves that the probability missing from a
finite cut at depth $n$ is at least
\[
  1/2-(48150002+48150000\cdot 5^{n+1})\eps .
\]
The extra step accounts for reporting the output. \texttt{depth\_cost}
gives the truncated lower estimate when the subtracted term is at
most $1/4$. \texttt{impossible} and \texttt{tape\_impossible} rule out
perfect privacy for the specified table.

\pa{The construction}
\texttt{construction} gives a binary posterior tree of depth at
most $2N+3$ for every $N$. \texttt{recurrence}, \texttt{dominated},
\texttt{total} and \texttt{deficit} use the two parity classes of the
geometric tails. \texttt{implement} gives the input-dependent
probability for one split at a positive prior. \texttt{matching}
checks the simulator weights given the successful masses.
\texttt{arbitrarily\_small} combines the trees with exact row repair
and arbitrarily small residual mass on every input.

\pa{Protocols and views}
\texttt{compile} implements each tree as a binary protocol.
On failure \texttt{Plan.fallback} transmits Alice's input
and uses \texttt{Plan.draw} for Bob's four-bit draw.
\texttt{Plan.Ready.exact\_law} proves the diagonal joint law
and \texttt{Plan.Ready.secure} proves simulation using the matched
mass at each leaf. The companion theorem
\texttt{Protocol.to\_tape\_sharp} preserves the error.
For $\eps>0$, \texttt{binary\_tapes} gives the bit bound,
exact law and security of both tape views. The theorem
\texttt{nine\_outputs} combines rationality, positivity and the
separation. The implementation uses independent uniform real tapes.
Conversion of local rational draws to fair coins is left to the text.

\pa{Expected communication}
For $0<\eps\le 5^{-30}$, \texttt{logarithmic} lower bounds a
finite sum of lengths weighted by terminal probabilities.
For countable alphabets,
\texttt{expected\_messages} gives the bound
$\log_5(1/\eps)/16$ on such a sum for the actual tape events,
under uniform independent inputs, almost-sure termination
and simulation. This allows infinite expectation.

\href{https://github.com/guyz/papers/tree/mpc-v3/2026/mpc/statistical-private-sampling}{Lean sources and verification guide}.

\end{document}